\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Tate's question on p-divisible groups over Z},pdfauthor={Fukuhiro Ueda}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{mainthm}{Main theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\WD}{WD}
\DeclareMathOperator{\HT}{HT}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spc}{sp}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ol}{\overline}
\newcommand{\one}{\mathbf 1}
\newcommand{\cO}{\mathcal O}
\newcommand{\GQ}{G_{\Q}}
\newcommand{\ssim}{\mathrm{ss}}
\newcommand{\atc}[3]{\href{https://github.com/openai/math/blob/c2ab1aacf3956511db957253dc2a81f987ce529a/preprints/The-arithmetic-tensor-curve-December-30-2026/#1/paper.tex\#L#2}{#3}}

\title[Tate's question on $p$-divisible groups]{Tate's question on $p$-divisible groups over $\Z$}
\author{Fukuhiro Ueda}
\address{Research Institute for Mathematical Sciences, Kyoto University, Kyoto 606--8502, Japan}
\email{fueda@kurims.kyoto-u.ac.jp}
\date{}

\begin{document}
\begin{abstract}
Tate asked whether every $p$-divisible group over $\Z$ is a product of
copies of $\Q_p/\Z_p$ and $\mu_{p^\infty}$. For odd $p$ we give three
conditional proofs of this assertion, using respectively the reciprocity,
Fontaine--Mazur and companion theorems stated in \emph{The arithmetic
tensor curve}. The first proof uses the nonexistence of level one
algebraic cusp forms of motivic weight one in arbitrary rank. For the
second we prove a criterion for good reduction of a simple abelian
variety over a number field in terms of a single nonzero subrepresentation
of its rational Tate module. The third proof uses a $3$-adic companion
and a theorem of Abrashkin. For $p=2$ we give the integral
classification unconditionally.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{intro}

Tate \cite[p.~162]{T} asks the following question.
\begin{quote}
\emph{Are there any $p$-divisible groups over $\Z$ other than products
of powers of $\mathbf G_m(p)$ and of $\Q_p/\Z_p$?}
\end{quote}
Here $\mathbf G_m(p)$ denotes the $p$-divisible group of the
multiplicative group. We write
\[
             E_p=(\Q_p/\Z_p)_{\Z}, \qquad M_p=\mu_{p^\infty}
\]
for the constant $p$-divisible group of height one and its Cartier
dual.

\begin{mainthm}
Let $G$ be a $p$-divisible group of height $h$ over $\Z$, and put
$d=\dim G_{\F_p}$. Suppose that $p$ is odd. Assume any one of the
following statements over $\Q$, in the cases specified below.
\begin{enumerate}
\item[\textup{(i)}] Algebraic cuspidal reciprocity
\cite[Theorem~18.1]{VIII}.
\item[\textup{(ii)}] The Fontaine--Mazur theorem in Hodge--Tate weights
zero and one \cite[Theorem~1.1]{XVII}.
\item[\textup{(iii)}] The existence of companions \cite[Theorem~1.3]{VI}.
\end{enumerate}
Then there is an isomorphism over $\Z$
\begin{equation}\label{product}
                   G\simeq E_p^{\,h-d}\times M_p^{\,d}.
\end{equation}
\end{mainthm}

We take the statements of \cite{VI,VIII,XVII} in the version of
30 December 2026 as hypotheses. It suffices to consider irreducible
representations unramified outside $p$, crystalline at $p$ and
having both weights $0$ and $1$ and no others. In (iii) one companion
at $3$ suffices.

The three deductions are separate, although the proofs of the
statements used are related. For instance, \cite[Theorem~18.1]{VIII}
uses \cite[Theorem~1.1]{VI}, and \cite{XVII} uses \cite[Theorem~1.3]{VI}
to form coefficient conjugates.

For $p=2$, put
\[
       H=(E_2\times M_2)/\langle(1/2,-1)\rangle .
\]
The denominator is the graph of the homomorphism $E_2[2]\to M_2[2]$
sending $1/2$ to $-1$. The group $H$ is a nonsplit extension of $E_2$
by $M_2$. We shall see in \S\ref{two} that every $2$-divisible group
over $\Z$ is isomorphic to
\[
             E_2^{\,h-d-r}\times M_2^{\,d-r}\times H^r
\]
for a unique $r$. This follows from Abrashkin's isogeny theorem
\cite[Theorem~4(b)]{A88} by an elementary calculation with lattices.
The integer $r$ can be read off from the action of complex conjugation
on the geometric points of $G[2]$.

Fontaine and Abrashkin \cite{A88,F} treated $p\le17$.
Demb\'el\'e and Schoof \cite{DS19,DS} treated $p=19$ and, under
the generalized Riemann hypothesis, the remaining primes up to $37$.
These works determine all simple finite flat commutative group schemes
of $p$-power order over $\Z$. Our argument only determines those
occurring as factors of $G[p^n]$.

For irreducible Galois representations of dimension two, the
nonexistence result we need was proved by Dieulefait
\cite[Theorem~3.1]{D} for odd $p$ and Wintenberger
\cite[Theorem~1]{W} for all $p$. Wintenberger
\cite[\S3, Corollaire~2]{W} deduced the isogeny decomposition for
$p$-divisible groups of height $2n$ admitting an action of an order
in a degree $n$ extension of $\Q_p$. A 2018 answer on MathOverflow \cite{MO}
proposed using the conjectural Langlands correspondence in arbitrary
rank and the explicit formula to answer Tate's question.

Our first proof occupies \S\S\ref{auto} and \ref{integral}. As in
Ribet's use of the vanishing of cusp forms of weight two and level two
\cite[Corollary~1.2]{R}, the point is to determine both the level and
the weight. Here crystallinity gives level one even at the coefficient
prime. The multiplicities of the two weights can be large, so one
needs a vanishing theorem which allows singular infinitesimal character.
The result of Chenevier and Lannes \cite[Introduction, Theorem~F]{CL}
has precisely this generality.

In \S\ref{fm} we show how to apply Fontaine's theorem on abelian
varieties over $\Z$ when only a summand of the Tate module is known
to satisfy the local conditions for good reduction. In \S\ref{change}
we use a companion to reduce to the known case of $3$.

\section{The proof by automorphic forms}\label{auto}

For a field $F$ of characteristic zero write $G_F=\Gal(\ol F/F)$.
We use covariant Tate modules and give the cyclotomic character
$\chi_p$ Hodge--Tate weight $1$. Put
\[
 T_pG=\varprojlim_n G[p^n](\ol\Q),\qquad
 V_pG=T_pG\otimes_{\Z_p}\Q_p .
\]
Representations $W$ of $\GQ$ over $\ol\Q_p$ are continuous and
defined over finite extensions of $\Q_p$. We write $\HT(W)$ for
the multiset of Hodge--Tate weights at $p$, when defined. We call
$W$ geometric if it is unramified outside finitely many primes and
de Rham at $p$.

\begin{theorem}\label{rational}
Let $p$ be odd. Assume one of \textup{(i)}--\textup{(iii)}
of the main theorem.
Let $W$ be an irreducible representation of $\GQ$ over $\ol\Q_p$,
unramified outside $p$ and crystalline at $p$. If all its Hodge--Tate
weights belong to $\{0,1\}$, then $W$ is either $\one$ or $\chi_p$.
\end{theorem}

\begin{lemma}\label{single}
Theorem~\ref{rational} holds unconditionally if $W$ has only one
Hodge--Tate weight.
\end{lemma}
\begin{proof}
If the weight is $i$, then $W(-i)$ is crystalline of weight zero,
hence unramified at $p$ by \cite[Proposition~8.3.5]{BC} applied
after restriction of scalars. It is thus unramified at all finite
primes. By Minkowski's discriminant bound, each finite quotient of
its image is trivial. Since the image is profinite, $W(-i)$ is
trivial. Irreducibility gives the assertion.
\end{proof}

\filbreak
\begin{proof}[Proof of Theorem~\ref{rational} under \textup{(i)}]
By Lemma~\ref{single} we may suppose that both weights occur and put $n=\dim W$. Fix an isomorphism
$\iota:\ol\Q_p\simeq\C$. We use the forward direction of
\cite[Theorem~18.1]{VIII}. It associates to $W$ an $L$-algebraic
cuspidal representation $\Sigma$ of $\GL_n(\A_\Q)$ with the following
properties.
\begin{enumerate}
\item At every finite prime $q$ the local Langlands parameter of
$\Sigma_q$ agrees with $\iota\WD_q(W)$, where $\WD_q$ denotes the
Weil--Deligne parameter. At $p$ this parameter is formed using
potentially semistable periods.
\item For some integer $w$ the restriction of the parameter at infinity
to $\C^\times\subset W_\R$ is
\begin{equation}\label{arch}
              \bigoplus_{i\in\HT(W)} z^i\bar z^{\,w-i}.
\end{equation}
The representation $\Sigma|\det|^{-w/2}$ is unitary.
\end{enumerate}

At every $q\ne p$ the parameter $\WD_q(W)$ is trivial on inertia and
has monodromy operator $N=0$. At $p$ the same assertions hold for
$\WD_p(W)$ by crystallinity. By (1) and the unramified local Langlands
correspondence, $\Sigma_q$ has a nonzero $\GL_n(\Z_q)$-fixed vector
for every $q$, including $q=p$. Thus $\Sigma$ has level one.

Conjugation by an element of $W_\R\setminus\C^\times$ interchanges
$z$ and $\bar z$. Thus the multiset of labels $i$ in \eqref{arch}
is invariant under $i\mapsto w-i$. As its support is $\{0,1\}$,
we have $w=1$, and the two multiplicities agree. Write $n=2m$ and put
\[
                       \pi=\Sigma|\det|^{-1/2}.
\]
The characters on $\C^\times$ in the parameter of $\pi_\infty$ are
$(z/|z|)^{\pm1}$, each with multiplicity $m$. Since $\pi$ has level one, its central character is trivial on
$\prod_q\Z_q^\times$. The parameter at infinity makes it trivial on
$\R_{>0}$. It is thus trivial by the equality
\[
             \A_\Q^\times=\Q^\times\R_{>0}\prod_q\Z_q^\times.
\]

In the terminology of \cite[\S\S1.2--1.3]{CT}, $\pi$ is an algebraic
cuspidal automorphic representation of level one with weights
\[
       \underbrace{\tfrac12,\ldots,\tfrac12}_{m},
       \quad \underbrace{-\tfrac12,\ldots,-\tfrac12}_{m}.
\]
Its motivic weight, twice its largest weight, is $1$.
By Chenevier and Lannes \cite[Introduction, Theorem~F]{CL}, the only
such representation of motivic weight less than $11$, in any rank,
is the trivial representation in rank one. This contradicts $n=2m$.
\end{proof}

\begin{remark}
For $m=1$ the vanishing is just $S_2(\mathrm{SL}_2(\Z))=0$. For
$m>1$ the weights are repeated. Neither regularity nor self-duality
is required in the result just used. Chenevier and Lannes attribute
the bound in weights less than $11$ to Mestre and Serre. See also
\cite[\S III, Remarque~1]{Me}.
\end{remark}

\section{From the rational Tate module to the group}\label{integral}

Write $T=T_pG$, $V=V_pG$, $a=h-d$ and $b=d$. For every $n\ge1$ the group $G[p^n]$ is
finite \'etale over $\Z[1/p]$, so $V$ is unramified outside $p$.
Since $G$ extends over $\Z_p$, the representation $V$ is crystalline
at $p$ \cite[Theorem~3.5(i)]{G}. Dualizing the Hodge--Tate decomposition
\cite[Corollary~2 to Theorem~3]{T} gives the weights $0$ and $1$ with multiplicities
$a$ and $b$, respectively.

Consider a composition series of $V\otimes_{\Q_p}\ol\Q_p$. It is
defined over a finite extension of $\Q_p$, since bases of its terms
involve only finitely many algebraic coordinates. Crystalline
representations are stable under subquotients and the Hodge--Tate
multiplicities are additive. Thus Theorem~\ref{rational} and the
Brauer--Nesbitt theorem give
\begin{equation}\label{semisimple}
                    V^{\ssim}\simeq \Q_p^a\oplus\Q_p(1)^b
\end{equation}
over $\Q_p$. To deduce \eqref{product} we must still control extensions
between the constituents and determine the integral lattice.

\filbreak
\begin{proposition}\label{passage}
Suppose that $p$ is odd. If \eqref{semisimple} holds, then
$G\simeq E_p^a\times M_p^b$ over $\Z$.
\end{proposition}

\begin{proof}
Intersect a $\GQ$-stable composition series of $V$ over $\Q_p$ with
$T$. The resulting filtration is saturated and its successive quotients
are free of rank one over $\Z_p$, with action through $\one$ or
$\chi_p$. Reduction modulo $p$ gives a full flag of
\[
                     T/pT=G[p](\ol\Q)
\]
with characters $\one$ and $\ol\chi_p$, where $\ol\chi_p$ denotes
the reduction of $\chi_p$.

Fix $n\ge1$. The filtration of $G[p^n]$ by the $G[p^j]$ has
successive quotients isomorphic to $G[p]$ by multiplication by
$p^{j-1}$. It follows that $G[p^n](\ol\Q)$ admits a filtration
with the same two types of factors. In terms of group schemes, one
takes the schematic closures of the subgroups of the generic fibre.
They are flat since their coordinate rings are torsion-free over $\Z$.
The successive quotients are finite flat of order $p$
\cite[Ch.~I, \S1(c)]{M}, hence are isomorphic to $\Z/p\Z$ or
$\mu_p$ by the classification of Tate and Oort \cite{OT}.

We apply Mazur \cite[Ch.~I, Proposition~4.5]{M}. To relate the
notation, choose an auxiliary prime $N\ge5$ different from $p$.
The filtration just obtained makes the restriction of $G[p^n]$
to $\Z[1/N]$ admissible in the sense of \cite[Ch.~I, \S1(f)]{M}.
It extends over $\Z$ by construction. The implication
\textup{(d)}$\Rightarrow$\textup{(b)} of that proposition gives a
decomposition of $T/p^nT$ into two submodules on which $\GQ$ acts
by $\one$ and by $\chi_p$ modulo $p^n$, respectively.

It remains to check compatibility in $n$. Fix a complex conjugation
$c\in\GQ$. Since $\chi_p(c)=-1$ and $2$ is a unit in $\Z_p$, the two
submodules are necessarily
\[
          \frac{1+c}{2}(T/p^nT), \qquad \frac{1-c}{2}(T/p^nT).
\]
The splitting at each level shows that these eigenspaces are
$\GQ$-stable even though $c$ need not be central. The projectors
commute with reduction in $n$. Passing to the limit gives
$T\simeq\Z_p^a\oplus\Z_p(1)^b$ as $\Z_p[\GQ]$-modules.

Over $\Q$ this gives an isomorphism of $p$-divisible groups.
Tate's full faithfulness theorem \cite[Theorem~4]{T} extends the
isomorphism and its inverse uniquely over $\Z$.
\end{proof}

This proves the main theorem under \textup{(i)}. In the next two
sections it suffices to prove Theorem~\ref{rational} under
\textup{(ii)} and \textup{(iii)}, respectively.

\section{The proof by the Fontaine--Mazur theorem}\label{fm}

The conclusion of \cite[Theorem~1.1]{XVII} concerns a direct summand
of a Tate module after extension of scalars. The following proposition
allows us to use the local properties of that summand. We write $V_pA$
for the rational Tate module of an abelian variety $A$.

\begin{proposition}\label{reduction}
Let $F$ be a number field, let $A$ be an abelian variety simple over
$F$, and let $U\ne0$ be a $\Q_p[G_F]$-submodule of $V_pA$. Let $v$
be a finite place of $F$ of residue characteristic $q$. Suppose that
$U$ is unramified at $v$ if $q\ne p$, and crystalline at $v$ if $q=p$.
Then $A$ has good reduction at $v$.
\end{proposition}

\begin{proof}
Put $D=\End_F(A)\otimes_{\Z}\Q$. This is a division algebra. By
Faltings' semisimplicity and isogeny theorems \cite{Fa}, there is an
idempotent
\[
   0\ne e\in D\otimes_{\Q}\Q_p
             =\End_{\Q_p[G_F]}(V_pA),\qquad eV_pA=U .
\]
The algebra $D\otimes_\Q\Q_p$ may have several simple factors. We
shall use the division algebra $D$ before extension of scalars.

\smallskip
\noindent\emph{Potential good reduction.}
Choose a finite Galois extension $K/F_v$ over which $A$ has split
semistable reduction. Let $R$ be the Raynaud extension of $A_K$ and
$Y$ its period lattice. Thus $R$ is an extension of an abelian
variety with good reduction by a split torus of dimension $t$, and
$Y$ is free of rank $t$ over $\Z$. Raynaud uniformization gives a
functorial exact sequence
\begin{equation}\label{raynaud}
  0\longrightarrow V_pR\longrightarrow V_pA
          \longrightarrow Y\otimes_{\Z}\Q_p\longrightarrow0
\end{equation}
of $G_K$-modules. See \cite[Ch.~III, \S7]{FC} and
\cite[Propositions~2.11 and~2.14]{G}.

We claim that $U\subset V_pR$. If $q\ne p$, the semiabelian scheme
giving $R$ over $\cO_K$ has finite \'etale $p^n$-torsion, so $V_pR$
is contained in $(V_pA)^{I_K}$, where $I_K$ is inertia. Both spaces
have dimension $2\dim A-t$. For the latter this follows by identifying
the inertia invariants with the rational Tate module of the identity
component of the N\'eron special fibre
\cite[Exp.~IX, \S2.2]{SGA}. Hence $V_pR=(V_pA)^{I_K}$, which contains
$U$. If $q=p$, the maximal crystalline subrepresentation of $V_pA$
over $K$ is $V_pR$ by the theorem of Coleman and Iovita in the form
of \cite[Theorem~5.3]{G}. Again it contains $U$.

By functoriality of \eqref{raynaud}, $e$ acts by zero on
$Y\otimes_{\Z}\Q_p$. If $t>0$, then $Y\otimes_{\Z}\Q$ is a nonzero
left vector space over $D$. On extending scalars we obtain a nonzero
free $D\otimes_{\Q}\Q_p$-module, on which $e$ cannot act by zero.
Thus $t=0$ and $A_K$ has good reduction.

\smallskip
\noindent\emph{Descent of good reduction.}
Let $\mathcal A/\cO_K$ be the good model and $B$ its special fibre
over the residue field $k$ of $K$. By the N\'eron mapping property,
the semilinear action of $\Gal(K/F_v)$ on $A_K$ extends to
$\mathcal A$. Each $\sigma$ in the inertia subgroup therefore induces
an automorphism $u_\sigma$ of $B$ over $k$. Write
$\spc$ for specialization of endomorphisms, extended by linearity
to $D$ and to $D\otimes_\Q\Q_p$. We shall show that
\begin{equation}\label{descent}
          (u_\sigma-1)\spc(e)=0
                 \quad\text{in }\End_k(B)\otimes_{\Z}\Q_p.
\end{equation}

Choose a $G_{F_v}$-stable lattice in $U$. It is the Tate module
of a $p$-divisible group $P$ over $\cO_{F_v}$. Indeed, for $q\ne p$
one takes the \'etale group attached to the unramified lattice.
For $q=p$ the weights of $U$ belong to $\{0,1\}$, since $U\subset V_pA$,
and one applies \cite[Theorem~3.5(iii)]{G} to the crystalline lattice.
Factor $e$ as the composite of the projection to $U$ and the inclusion
of $U$ in $V_pA$. By \cite[Theorem~4]{T} these maps extend uniquely
up to isogeny to maps
\[
        \mathcal A[p^\infty]\longrightarrow P_{\cO_K}
                       \longrightarrow \mathcal A[p^\infty].
\]
Uniqueness makes the maps equivariant for the semilinear actions. Their
composite is the endomorphism induced by $e$. Inertia acts trivially
on the special fibre of $P_{\cO_K}$ because $P$ is defined over
$\cO_{F_v}$. Thus $(u_\sigma-1)\spc(e)$ kills $B[p^\infty]$ up to isogeny.

The map
\[
       \End_k(B)\otimes_{\Z}\Z_p
             \longrightarrow\End_k(B[p^\infty])
\]
is injective. Indeed, an endomorphism of $B$ killing the group
scheme $B[p^n]$ factors through $[p^n]:B\to B$. Hence restriction
to $B[p^n]$ detects an endomorphism modulo $p^n\End_k(B)$.
Since $\End_k(B)$ is finite free over $\Z$, passage to the inverse
limit proves injectivity. Inverting $p$ gives \eqref{descent}.

If $u_\sigma\ne1$, the $\Q$-linear map
\[
          D\longrightarrow\End_k(B)\otimes_{\Z}\Q,\qquad
          x\longmapsto (u_\sigma-1)\spc(x)
\]
is injective, since every nonzero $x\in D$ is invertible. It remains
injective after extension of scalars to $\Q_p$. Equation
\eqref{descent} contradicts $e\ne0$. Thus $u_\sigma=1$ for all
$\sigma$ in inertia. By smooth proper base change, inertia at $v$
acts trivially on $V_\ell A$ for $\ell\ne q$. The
N\'eron--Ogg--Shafarevich criterion \cite[Exp.~IX, Corollaire~2.2.9]{SGA}
now gives good reduction over $F_v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rational} under \textup{(ii)}]
By Lemma~\ref{single} we may suppose that both $0$ and $1$ occur.
By \cite[Theorem~1.1]{XVII}, there is an abelian variety $A$ simple
over $\Q$ such that $W$ is a direct summand of
$V_pA\otimes_{\Q_p}\ol\Q_p$.

Choose a finite extension $L/\Q_p$ over which $W$ and its inclusion
are defined. Write $W_L$ for this model. Composing the inclusion
$W_L\hookrightarrow V_pA\otimes_{\Q_p}L$ with $1\otimes\lambda$ for
a suitable $\Q_p$-linear form $\lambda:L\to\Q_p$ gives a nonzero
$\GQ$-map from the restriction of scalars of $W_L$ to $V_pA$.
Its image $U$ is unramified outside $p$ and crystalline at $p$.
Proposition~\ref{reduction} gives good reduction of $A$ at every
finite prime. This contradicts Fontaine's theorem \cite{F} that
there is no abelian scheme of positive relative dimension over $\Z$.
\end{proof}

Proposition~\ref{passage} completes the proof of the main theorem
under \textup{(ii)}.

\section{The proof by changing the prime}\label{change}

We first record the passage from a crystalline lattice to a
$p$-divisible group over $\Z$.

\begin{lemma}\label{gluing}
Let $\ell$ be a prime and $T'$ a finite free $\Z_\ell$-module with
a continuous action of $\GQ$ unramified outside $\ell$. Suppose that
$T'\otimes_{\Z_\ell}\Q_\ell$ is crystalline at $\ell$ with weights
in $\{0,1\}$. There exists an $\ell$-divisible group $P$ over $\Z$
with $T_\ell P\simeq T'$.
\end{lemma}

\begin{proof}
The restriction of $T'$ to $G_{\Q_\ell}$ gives an $\ell$-divisible
group over $\Z_\ell$ by \cite[Theorem~3.5(iii)]{G}. Over $\Z[1/\ell]$
the modules $T'/\ell^nT'$ give a system of finite \'etale group
schemes. The two systems agree over $\Q_\ell$, since both have
geometric points $T'/\ell^nT'$ with the prescribed local action.
By the equivalence of categories in \cite[Proposition~2.3]{S}
they glue, together with their transition maps, to finite flat group
schemes over $\Z$. The exactness conditions for an $\ell$-divisible
group can be checked over the faithfully flat cover formed by
$\Z[1/\ell]$ and $\Z_\ell$. This gives $P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rational} under \textup{(iii)}]
Suppose that $W$ has both weights. We use \cite[Theorem~1.3]{VI}
with the single representation $W$ and the ground field $\Q$.
Choose a place above $3$ of the number field supplied by that theorem.
We obtain a geometric representation $W_3$ over a finite extension
$L/\Q_3$ with the same Hodge--Tate weights as $W$ and the same
Weil--Deligne parameters at every finite prime, under the coefficient
comparisons. If $p=3$, we can simply take a model of $W$ for $W_3$.

At every finite prime the Weil--Deligne parameter of $W$ is trivial on
inertia and has $N=0$. Thus $W_3$ is unramified outside $3$, including
at $p$ when $p\ne3$. At $3$ the representation $W_3$ is de Rham,
hence potentially semistable. Triviality on inertia of its Weil--Deligne
representation and the equality $N=0$ then imply that $W_3$ is
crystalline \cite[\S2.21, pp.~80--81]{Gee}. This is where we use compatibility
at both coefficient primes.

Regard $W_3$ as a $\Q_3$-representation and choose a stable
$\Z_3$-lattice. By Lemma~\ref{gluing} the lattice is the Tate module
of a $3$-divisible group over $\Z$. By Abrashkin
\cite[Theorem~4(a)]{A88} this group is a product of copies of $E_3$
and $M_3$. The action of $L$ commutes with $\GQ$, so it preserves
the two character spaces. Hence, over $L$,
\[
                   W_3\simeq L^{\,s}\oplus L(1)^{\,t}
\]
for some $s,t\ge0$. At each prime $q\nmid 3p$ the characteristic
polynomial of arithmetic Frobenius on $W$ is therefore
\[
             \det(X-\mathrm{Frob}_q\mid W)=(X-1)^s(X-q)^t.
\]
By the Chebotarev density and Brauer--Nesbitt theorems,
$W\simeq\one^{\oplus s}\oplus\chi_p^{\oplus t}$. This contradicts
irreducibility and the occurrence of both weights.
\end{proof}

Together with Proposition~\ref{passage}, this gives the third proof
of the main theorem. We have used no irreducibility assertion for
the companion. The change to $3$ in dimension two already occurs
in Wintenberger's argument \cite{W}.

\section{The classification at \texorpdfstring{$2$}{2}}\label{two}

The results of this section are unconditional. Abrashkin gave a nonsplit example of height two in \cite{A76}. We
describe the exceptional factor as a quotient of a split group and
then recover the full classification from the isogeny theorem.

Let $X=E_2\times M_2$ and let $\Gamma$ be the graph of the map
$E_2[2]\to M_2[2]$ of \S\ref{intro}. Projection onto $E_2[2]$
identifies $\Gamma$ with the constant group of order two over $\Z$.
Write $f:X\to H=X/\Gamma$ for the quotient. Explicitly, in the
category of fppf sheaves,
\[
         H[2^n]=[2^n]^{-1}(\Gamma)/\Gamma,\qquad
         [2^n]^{-1}(\Gamma)\subset X[2^{n+1}].
\]
The inverse image is finite flat of order $2^{2n+1}$, being the
pullback of $[2^n]:X[2^{n+1}]\to X[2]$ along $\Gamma\hookrightarrow X[2]$.
Its quotient by $\Gamma$ is finite flat of order $2^{2n}$.
As $[2]$ is surjective on $X$ for the fppf topology, so is $[2]$
on $H$. Thus $H$ is a $2$-divisible group of height two.

\begin{lemma}\label{exception}
There is a nonsplit exact sequence over $\Z$
\begin{equation}\label{nonsplit}
              0\longrightarrow M_2\longrightarrow H
                   \longrightarrow E_2\longrightarrow0 .
\end{equation}
The action of complex conjugation $c$ on $H[2](\ol\Q)$ satisfies
$\rank_{\F_2}(c-1)=1$.
\end{lemma}
\begin{proof}
The maps are $y\mapsto f(0,y)$ and $f(x,y)\mapsto 2x$. Exactness
follows from the isomorphism $\Gamma\to E_2[2]$. Choose
$i\in\ol\Q$ with $i^2=-1$. The point $P=f(1/4,i)$ is killed by $2$
because $2(1/4,i)=(1/2,-1)$ in $X$. We have
\[
                   (c-1)P=f(0,-1)\ne0 .
\]
Since $(c-1)^2=0$ on the two-dimensional space $H[2](\ol\Q)$,
the rank is one. On $X[2](\ol\Q)$ complex conjugation acts trivially,
so \eqref{nonsplit} cannot split.
\end{proof}

\begin{theorem}\label{dyadic}
Let $G$ be a $2$-divisible group of height $h$ over $\Z$ and put
$a=h-\dim G_{\F_2}$ and $b=\dim G_{\F_2}$. Then
\begin{equation}\label{classification}
          G\simeq E_2^{\,a-r}\times M_2^{\,b-r}\times H^r,
        \qquad 0\le r\le\min(a,b).
\end{equation}
The integer $r$ is uniquely determined by
\begin{equation}\label{invariant}
           r=\rank_{\F_2}\bigl(c-1\mid G[2](\ol\Q)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Put $T=T_2G$ and $V=V_2G$. Abrashkin's theorem
\cite[Theorem~4(b)]{A88} gives an isogeny decomposition, so that
\[
             V=V_+\oplus V_-,\qquad
             V_+\simeq\Q_2^a,\quad V_-\simeq\Q_2(1)^b.
\]
The multiplicities follow from the Hodge--Tate weights. The two
summands are the eigenspaces of $c$. Put $L_\pm=T\cap V_\pm$ and
$L=L_+\oplus L_-$. For $t\in T$ we have $(1\pm c)t\in L_\pm$,
and consequently
\[
                         L\subset T\subset\tfrac12 L.
\]
Multiplication by two gives an injection
\[
     T/L\longrightarrow L/2L=L_+/2L_+\oplus L_-/2L_-,
                  \qquad t+L\longmapsto 2t+2L .
\]
Each of the two projections is injective on the image. Indeed,
write $t=t_++t_-$ according to the rational decomposition. If
$2t_+\in 2L_+$, then $t_+\in L_+$ and $t_-=t-t_+\in L_-$.
The argument for the other projection is identical.

It follows that the image is the graph of an isomorphism between
subspaces of $L_+/2L_+$ and $L_-/2L_-$ of the same dimension
$r=\dim_{\F_2}(T/L)$. Lift bases adapted to this isomorphism to
bases $e_1,\ldots,e_a$ and $f_1,\ldots,f_b$ of $L_+$ and $L_-$.
Then
\begin{equation}\label{paired}
                   T=L+\sum_{j=1}^r\Z_2\,\frac{e_j+f_j}{2}.
\end{equation}
These basis changes respect the Galois action since it is scalar
on each rational summand.

To identify a paired summand in \eqref{paired}, use $V_2f$ to view
$T_2H$ as an overlattice of $T_2X$ in $V_2X$. Under the canonical
identification $V_2X/T_2X=X(\ol\Q)$ we have
\[
           (V_2f)^{-1}(T_2H)/T_2X
                =(\ker f)(\ol\Q)=\langle(1/2,-1)\rangle .
\]
If $e$ and $f'$ generate $T_2E_2$ and $T_2M_2$, respectively, the
point $(1/2,-1)$ is the class of $(e+f')/2$. Thus each paired
summand is isomorphic to $T_2H$. The remaining lines give $T_2E_2$
and $T_2M_2$. Tate's theorem \cite[Theorem~4]{T} yields
\eqref{classification}. Finally Lemma~\ref{exception} gives
\eqref{invariant}, which proves uniqueness.
\end{proof}

\section*{Acknowledgments}
The author used ChatGPT to work out the details of the automorphic
argument, to develop the other two proofs and to assist with the
references and the exposition.

\end{document}